\documentclass[11pt]{article}
\usepackage[T1]{fontenc}
\usepackage{aimr-frontmatter}
\newcommand{\PaperAssuranceStatus}[1]{%
  \par\noindent\textbf{Assurance status.} #1\par\medskip}
\ifdefined\pdfgentounicode
  \input{glyphtounicode}\pdfgentounicode=1
\fi
\usepackage{lmodern,amsmath,amssymb,amsthm,mathtools,booktabs,array,longtable}
\usepackage[margin=1in]{geometry}
\usepackage{microtype}
\usepackage[colorlinks=true,linkcolor=blue,citecolor=blue,urlcolor=blue]{hyperref}
\usepackage{enumitem,needspace}
\setlist{nosep,topsep=4pt}
\newtheorem{theorem}{Theorem}[section]
\newtheorem{lemma}[theorem]{Lemma}
\newtheorem{proposition}[theorem]{Proposition}
\newtheorem{corollary}[theorem]{Corollary}
\theoremstyle{definition}

\theoremstyle{remark}

\newcommand{\F}{\mathbb F_2}
\newcommand{\Z}{\mathbb Z}

\newcommand{\PP}{\mathcal P}
\newcommand{\CC}{\mathcal C}
\newcommand{\DD}{\mathcal D}
\newcommand{\supp}{\operatorname{supp}}
\newcommand{\eps}{\varepsilon}

\newcommand{\bin}[2]{\binom{#1}{#2}}
\DeclareMathOperator{\wt}{wt}
\PaperTitle{Canonical integer lifts for quadratic-free quartic Boolean Hessian systems}
\PaperAuthors{Robert Barritz}
\PaperPublicVersion{1}
\PaperEditionDate{27 October 2026}
\hypersetup{pdftitle={Canonical integer lifts for quadratic-free quartic Boolean Hessian systems},pdfauthor={Robert Barritz},pdfsubject={Preprint; Version 1; edition date 27 October 2026; candidate results under AIM-R v2.6}}
\begin{document}
\PaperTitleBlock
\begin{abstract}
We consider Boolean set functions whose discrete Hessian triangles never
contain exactly two ones. For functions of algebraic degree at most four
with zero quadratic part, we prove that replacing each supported nonlinear
algebraic-normal-form coefficient by the integer $+1$ gives a full integer
flag-incidence lift. The ground set can have arbitrary finite size, and
the affine part can be lifted arbitrarily. The proof classifies the cubic
support, isolates every permitted quartic attachment, and reduces the
remaining quartic support to a three-colored matching argument. The
resulting Hessians are nonnegative integer counts; with the opposite sign
the potential is a gross-substitutes set function in the unrestricted
convention. The classical tetrad-code classification gives an optional
interpretation, but is not a premise of the lifting proof.
\end{abstract}
\PaperAssuranceStatus{The principal results are candidates under AIM-R v2.6
Accepted~\cite{AIMR}. The established-status threshold has not been met:
the general proof has no complete mechanical verification or qualified
human examination.}

\section{The parity-to-integer question}
Let $E$ be a finite set. We identify a subset $S\subseteq E$ with its
zero-one indicator vector, and write $Ui=U\cup\{i\}$ and
$Uij=U\cup\{i,j\}$. A Boolean function has a unique algebraic normal form
over $\F$. For $A\subseteq E$, put
\[
 x_A(S)=[A\subseteq S]=\prod_{a\in A}x_a(S).
\]
Our hypothesis is that
\begin{equation}\label{eq:anf}
 F=L+\sum_{A\in\CC}x_A+\sum_{T\in\DD}x_T\quad\text{over }\F,
\end{equation}
where $L$ is affine, $\CC$ is a family of triples, and $\DD$ is a family
of four-sets. Thus the degree is at most four and the quadratic ANF part
vanishes. All coordinates in this statement are the original Boolean
coordinates. Adding an affine output function cannot remove a quadratic
part, and arbitrary changes of Boolean input basis are not being allowed.

For distinct $i,j\notin U$, define the Boolean Hessian
\begin{equation}\label{eq:boolh}
 H^F_U(ij)=F(Uij)+F(Ui)+F(Uj)+F(U)\in\F.
\end{equation}
Call $F$ a \emph{reciprocal erasure system}, abbreviated RES, when every
available triangle satisfies
\begin{equation}\label{eq:res}
 (H^F_U(ij),H^F_U(ik),H^F_U(jk))
 \in\PP:=\{000,100,010,001,111\}.
\end{equation}
In other words exactly two ones are forbidden. This is a restriction on
the Boolean Hessians, not the name of a new ambient valuation class.

An \emph{integer full lift} of $F$ is a function $G:2^E\to\Z$ with
$G(S)\equiv F(S)\pmod2$ for every $S$, such that
\begin{equation}\label{eq:full}
 \min_{i\in J\setminus I}\bigl(G(Ii)+G(J\setminus\{i\})\bigr)
 \quad\text{is attained at least twice}
 \qquad (|I|+2\leq |J|).
\end{equation}
Here $I,J$ range over all subsets of $E$; they need not be nested or
disjoint. The size inequality guarantees at least two terms. This is the
complete-cube integer flag-incidence condition used in~\cite{Barritz}.
All heights are finite, and there is no symmetry or height-bound
hypothesis.

\begin{theorem}[Canonical positive lift]\label{thm:main}
Suppose that $F$ has the form~\eqref{eq:anf} and is RES. For every integer
affine function $\ell$ whose parity is $L$, the function
\begin{equation}\label{eq:positive}
 G=\ell+\sum_{A\in\CC}x_A+\sum_{T\in\DD}x_T
 \quad\text{over }\Z
\end{equation}
is an integer full lift. Every ordinary discrete Hessian of $G$ is
nonnegative.
\end{theorem}

The conclusion selects a particular lift: every supported cubic or
quartic monomial keeps coefficient $+1$. No search for heights or chosen
even correction is needed. The affine term is free because its Hessians
vanish. The proof is completed in Section~\ref{sec:completion}.

\begin{corollary}\label{cor:gs}
In the unrestricted finite set-function convention, $-G$ in
\eqref{eq:positive} is an integer gross-substitutes, equivalently
$M^{\natural}$-concave, function with parity $F$. If empty-set
normalization is imposed, an exactly parity-preserving normalized choice
requires $F(\varnothing)=0$.
\end{corollary}

The normalization qualifier concerns only that convention: a function
with value zero at $\varnothing$ cannot have odd prescribed parity there.
We do not impose monotonicity or nonnegativity of function values.

\subsection{A forced quartic and the general obstacle}
Suppose $abc$ and $ade$ are the only cubic terms on their five-point
restriction, where monomial notation suppresses the $x$'s. The RES
equations on these coordinates force the quartic
$bcde$ and exclude the other four quartics; see
Lemma~\ref{lem:rules}. The resulting positive potential is
\begin{equation}\label{eq:example}
 abc+ade+bcde=E_2(a,bc,de).
\end{equation}
Here $E_r$ denotes an elementary symmetric sum in its displayed arguments.
For example, at context $\{c,e\}$ with directions $a,b,d$, the potential
$abc+ade$ has Hessians $(1,1,0)$. The extra $bcde$ changes the last entry
to one. This illustrates why quartic terms cannot simply be ignored.

The main problem is global. Classifying the cubic support does not
separate the full polynomial: quartics may still connect different
cubic components or attach unused coordinates. Our proof first controls
all such interactions and establishes actual separation of nonlinear
terms. Only then can nonnegative component lifts be summed. A direct
colored-context argument handles the pure-quartic remainder.

\subsection{Context and contribution}
The surrounding exchange geometry is established mathematics. Lehmann's
Ultra/Exchange equivalence gives the local-to-full bridge used below;
his submodular-Ultra characterization gives the substitutes interpretation
\cite[Theorems 2 and 3]{Lehmann}. Symmetric potentials are already Ultra
\cite[Section 9.1]{Lehmann}. Compatible sums and Hessian integrability
are studied explicitly by Balkanski and Paes Leme
\cite[Section 5 and Appendix D]{BPL}. Their classification for four items
is a different restriction from degree four on arbitrarily many items.

Coding theory also precedes this question. Hajek constructs code-based
speckled substitutes valuations~\cite[Section 6]{Hajek}. The residual
quartet families below have a classical tetrad-code interpretation, whose
irreducible list is recorded in~\cite[Section 1.1]{EK}. Weighted-hypergraph
representations of set functions are standard~\cite[Section 1.1]{Feige}.
Neither the representation nor the coding connection is claimed as new.
The specific contribution here is the exhaustive implication from the
Boolean hypothesis~\eqref{eq:res}, together with the degree and quadratic
restriction, to the uncorrected integer count~\eqref{eq:positive}.

The earlier companion~\cite{Barritz} treats the smallest RES obstruction
and general cubic lifting. It does not contain the mixed cubic-quartic
attachment theorem proved here. We do not repeat its census or obstruction
proof. The present argument is analytic and has no finite computation
premise.

\section{Hessian counts and the complete-cube bridge}\label{sec:prelim}
For a real set function $G$, its ordinary Hessian is
\begin{equation}\label{eq:inth}
 h^G_U(ij)=G(Uij)-G(Ui)-G(Uj)+G(U).
\end{equation}
We use the minimum convention: an integer triangle is admissible when
its minimum is attained at least twice. Negating the function gives the
maximum convention used for Ultra valuations.

\begin{lemma}[Counts and restrictions]\label{lem:counts}
For the function~\eqref{eq:positive},
\begin{equation}\label{eq:count}
 h^G_U(ij)=\#\{A\in\CC:ij\subseteq A\subseteq Uij\}
       +\#\{T\in\DD:ij\subseteq T\subseteq Uij\}.
\end{equation}
In particular its Hessians are nonnegative. Adding an affine function
does not change any Hessian. Setting coordinates to zero preserves the
RES condition and the hypotheses on Boolean ANF degree and quadratic
part. Restricting an integer function to any coordinate face preserves
its repeated-minimum Hessian condition.
\end{lemma}
\begin{proof}
In~\eqref{eq:inth} a monomial cancels unless it contains both directions
and its remaining variables lie in $U$. In that case its contribution
is one. Affine monomials cancel. A zero restriction deletes monomials
and reads original Hessian triangles in the same contexts. An integer
face restriction also reads original triangles, with the coordinates
fixed to one included in their contexts.
\end{proof}

The two uses of restriction are distinct. Fixing a Boolean coordinate
to one can create lower-degree terms, including quadratics. We use that
operation only after an integer repeated-minimum assertion is proved,
not to assume that the zero-quadratic class is closed under all faces.

\begin{proposition}[Complete-cube bridge]\label{prop:bridge}
For a finite real function on $2^E$, repeated minimum in every Hessian
triangle is equivalent to~\eqref{eq:full}.
\end{proposition}
\begin{proof}
The local row, obtained from $I=U$, $J=Uijk$, has its three terms equal
to a common constant plus $h_U(jk),h_U(ik),h_U(ij)$, respectively. Thus
the full condition implies the Hessian condition.

Conversely put $v=-G$. Repeated minima for $h^G$ mean repeated maxima
for the complementarities of $v$, which is Lehmann's Ultra property.
By the established Ultra/Exchange equivalence
\cite[Definitions 4 and 6, Lemma 2 and Theorem 2]{Lehmann}, if
$|A|\leq|B|$ and $e\in A\setminus B$, some $f\in B\setminus A$ satisfies
\[
 v(A)+v(B)\leq v(A-e+f)+v(B-f+e).
\]
Lehmann's convention explicitly permits arbitrary finite real-valued
functions, without monotonicity, nonnegativity or empty-set normalization
\cite[Section 2]{Lehmann}. For a selected term $e\in J\setminus I$ in~\eqref{eq:full},
take $A=Ie$ and $B=J-e$. Then $|A|\leq|B|$ and
$e\in A\setminus B$. The exchange element lies in $J\setminus(Ie)$ and
gives
\[
 G(Ie)+G(J-e)\geq G(If)+G(J-f).
\]
Every term has a distinct term no larger than itself. Apply this to a
minimizing term. The proof does not require nesting of $I,J$, a sign
restriction or monotonicity.
\end{proof}

\begin{lemma}[Disjoint nonnegative gluing]\label{lem:glue}
Suppose nonlinear terms separate on disjoint vertex sets. If each
component potential has nonnegative Hessians with repeated minima, so
does their sum, with any additional affine term.
\end{lemma}
\begin{proof}
Cross-component Hessians vanish. A triangle inside one component has
its stated property. A triangle spanning components has two zero
entries and one nonnegative entry, or three zeros. These exhaust the
possibilities.
\end{proof}

Nonnegativity and actual separation are essential to this argument.
It is not a closure assertion for arbitrary sums of Ultra functions.
In particular, separation of cubic support alone will not suffice.

\begin{proof}[Proof of Corollary~\ref{cor:gs}, assuming Theorem~\ref{thm:main}]
The Hessians of $v=-G$ are nonpositive, so $v$ is submodular, and their
maxima repeat, so $v$ is Ultra. The standard characterization
\cite[Theorem 3, Definition 8 and Appendix C]{Lehmann} makes $v$ substitutes
in the unrestricted finite set-function convention. Its parity is $F$
because minus one is one modulo two. If $F(\varnothing)=0$, choose the
constant of $\ell$ to be zero to normalize $v$. If that parity is odd,
no function with exactly that parity can be zero at $\varnothing$.
\end{proof}

\section{The pure-quartic counting argument}\label{sec:pure}
We first treat $F=\sum_{T\in\DD}x_T$ with only quartic terms; an affine
part can always be restored. The purpose is a counting lemma, independent
of the named code families, that will also apply to certain augmented
cubic components.

\begin{lemma}[Five-set closure]\label{lem:purefive}
On any five-set, the quartic support of a pure-quartic RES has size zero,
one or five.
\end{lemma}
\begin{proof}
Index its five possible quartets by their omitted point. At the context
complementary to an available triple, the three Hessians are those
three omitted-point marks in reverse pair order. If there were two,
three or four marks in total, a triple with two marked and one unmarked
point would violate~\eqref{eq:res}.
\end{proof}

Call $B$ a \emph{complete quartic block} if all its four-subsets occur.
If $|B|\geq4$ and a quartic $abcx$ has three points in $B$ and $x\notin B$,
then $B+x$ is complete. Indeed, adjacent triples of $B$ have a four-point
union. Its internal quartet together with one already known quartet
through $x$ completes that five-set by Lemma~\ref{lem:purefive}. The graph
of triples of $B$ under one-point replacement is connected, so every
triple propagates. This explains the maximal-block terminology below.

\Needspace{7\baselineskip}
\begin{lemma}[Isolation of large quartic blocks]\label{lem:pureisolate}
A maximal complete quartic block $B$ of size at least five has no
quartic meeting both $B$ and its complement.
\end{lemma}
\begin{proof}
Three-point intersections with $B$ are excluded by the preceding
propagation. Fix outside $x,y$ and put $v_{pq}=t_{pqxy}$ for $p,q\in B$,
where $t_T$ is the quartic coefficient. The graph $v$ on $B$ is a
matching: at context $\{q,y\}$ with directions $p,r,x$, its triangle is
$(0,v_{pq},v_{rq})$.

If $v_{ab}=1$, select three distinct $c,d,e\in B\setminus\{a,b\}$.
For $c,d$ among them, the triangle with directions $a,c,x$ at context
$\{b,d,y\}$ has entries
\[
 H_{ac}=1,\qquad H_{ax}=1,\qquad H_{cx}=v_{cd}.
\]
The first one is from $abcd$, the second from $abxy$. All terms with
three $B$ points and an outside point vanish, and the matching property
removes the remaining competing edges. Thus $v_{cd}=1$. Using $c,e$
instead also forces $v_{ce}=1$, contradicting the matching property.
There are no two-point intersections with $B$.

For fixed outside $x,y,z$, put $u_p=t_{pxyz}$. The triangle on $p,q,x$
at $\{y,z\}$ is now $(0,u_p,u_q)$, so at most one $u_p$ is one. If
$u_a=1$, choose distinct $b,c,d\in B\setminus\{a\}$. At context
$\{c,d,y,z\}$ with directions $a,b,x$ the triangle is $(1,1,0)$:
the surviving terms are $abcd$ for the first entry and $axyz$ for
the second. This is forbidden. The one-point intersections vanish too.
\end{proof}

Distinct maximal blocks of size at least five are disjoint by isolation.
Remove their vertices by a zero restriction. In the remaining family,
no two quartets meet in three points, since such a pair would complete
a five-set and belong to a removed block.

\begin{lemma}[Residual quartets]\label{lem:residual}
In this remaining family, distinct terms intersect in zero or two points.
Whenever two terms intersect in two points, their symmetric difference
is another term.
\end{lemma}
\begin{proof}
If $abcd,abef$ occur, use directions $c,e,a$ at context $\{b,d,f\}$.
The $ca$ and $ea$ Hessians are one, from those two known terms; all
competitors meet one of them in three points. The $ce$ Hessian is just
$t_{cdef}$. Hence $cdef$ occurs. This proves the symmetric-difference rule.

Suppose instead that $abcd,aefg$ meet only in $a$. At directions
$a,b,e$ and context $\{c,d,f,g\}$, the $ab$ and $ae$ Hessians are one.
The $be$ Hessian can receive terms only from
\[
 bcef,\quad bceg,\quad bdef,\quad bdeg,
\]
since $becd$ and $befg$ have forbidden three-point intersections.
At least one displayed term must occur. Rename $c,d$ and $f,g$ so it
is $bcef$. Its intersection with $abcd$ is $bc$, so the rule just
proved supplies $adef$. This meets $aefg$ in three points, a contradiction.
\end{proof}

The next lemma uses only its stated support properties, not an RES
hypothesis. That distinction makes its later reuse legitimate.

\begin{lemma}[Colored-context count]\label{lem:colored}
Let $\mathcal T$ be a four-uniform family in which distinct terms have
intersection zero or two, and the symmetric difference of terms with
intersection two belongs to $\mathcal T$. The positive integer potential
$Q=\sum_{T\in\mathcal T}x_T$ has repeated Hessian minima.
\end{lemma}
\begin{proof}
Fix available directions $a,b,c$ and a context $U$. Color a context
pair $rs$ by $A$, $B$ or $C$ when respectively $abrs$, $acrs$ or $bcrs$
is in $\mathcal T$. No pair has two colors, and each color is a matching,
because otherwise the corresponding terms would meet in three points.
Edges of different colors cannot be disjoint: their quartets would
meet only in the shared direction. An $A$ edge $rs$ and a $B$ edge $rt$
force the $C$ edge $st$ by symmetric difference. The analogous rules
hold under permutation of the colors.

If two colors occur, their edges meet and force a rainbow triangle,
say $A:rs$, $B:rt$, $C:st$. Any further $A$ edge must avoid $r,s$ but
meet both $rt$ and $st$, so it is $tv$ for a new vertex $v$. The closure
rule forces $C:rv$ and $B:sv$, completing a $K_4$ whose colors are
perfect matchings. No further edge can occur: it would have to avoid
all four vertices used by its own color while meeting an edge of another
color. The same reasoning applies to a first extra edge of either
other color. Thus the nonisolated colored graph is exactly one of
\[
 \text{a monochromatic matching},\qquad
 \text{a rainbow triangle},\qquad
 \text{a properly three-colored }K_4.
\]
The three integer Hessians count edges of each color. Up to permutation,
they are $(k,0,0)$ for $k\geq0$, $(1,1,1)$ or $(2,2,2)$. Their minima
repeat in every case.
\end{proof}

\begin{proposition}[Pure-quartic positive lift]\label{prop:pure}
Every pure-quartic RES, with any affine part restored, lifts by its
positive integer ANF.
\end{proposition}
\begin{proof}
On an isolated complete quartic block $B$, the potential is
$E_4(B)=\bin{|S\cap B|}{4}$ and all within-block Hessians equal
$\bin{|U\cap B|}{2}$. The residual support satisfies
Lemma~\ref{lem:colored} by Lemma~\ref{lem:residual}. All Hessians are
nonnegative, so Lemma~\ref{lem:glue} joins the pieces. Parity is literal
coefficient reduction, and Proposition~\ref{prop:bridge} gives all full
relations. Empty support and ground sets smaller than four cause no
exception.
\end{proof}

Appendix~\ref{app:codes} identifies the residual family as a tetrad
system. The classical code list is not used anywhere in the preceding
argument.

\section{Rigidity of the cubic support}\label{sec:cubic}
Return to~\eqref{eq:anf}, with the affine part removed. A cubic block
means a subset $B\subseteq E$ with $|B|\geq3$ on which every triple
is a cubic term. Maximality is among these blocks. Connected components
in this section refer to the cubic hypergraph only. Quartics are not
yet asserted to respect them.

\begin{lemma}[Cubic block closure]\label{lem:cubicblocks}
Every four-set contains zero, one or all four cubic terms. The maximal
complete cubic blocks meet in at most one point, and every cubic term
belongs to one of them.
\end{lemma}
\begin{proof}
At singleton contexts quartics contribute nothing, so the omitted-point
argument of Lemma~\ref{lem:purefive}, now on four points, applies to the
cubic marks. For a supported pair $ab$ define
\[
 B_{ab}=\{a,b\}\cup\{x:abx\text{ is cubic}\}.
\]
If $x,y\in B_{ab}\setminus\{a,b\}$, completion of $abxy$ gives $axy$
and $bxy$. For three such points $x,y,z$, the terms $axy,axz$ then
complete $axyz$ and give $xyz$. Thus $B_{ab}$ is complete. Every complete
block containing $ab$ lies in $B_{ab}$. Consequently two maximal blocks
sharing a pair coincide, proving the assertion.
\end{proof}

We will repeatedly use three five-point rules. Their coefficient
derivations, and a further completion argument, are given in
Appendix~\ref{app:rules}; they are not appeals to a finite catalogue.

\Needspace{12\baselineskip}
\begin{lemma}[Five-point rules]\label{lem:rules}
The following assertions hold for zero-quadratic degree-at-most-four RES.
\begin{enumerate}[label=\textup{(\Alph*)}]
\item If $abc,ade$ belong to distinct maximal cubic blocks, the only
cubic terms on their five-point union are these two, and its quartic
support is exactly $\{bcde\}$.
\item If $B$ is a complete cubic four-block and no cubic on $B+x$ uses
$x$, the quartic support there is empty, $\{B\}$, or all five quartets.
\item If the sole cubic on $abc+r+s$ is $abc$, its quartic support is
one of
\[
 \varnothing,\quad \{abcr\},\quad\{abcs\},\quad
 \{abrs,acrs,bcrs\}.
\]
\end{enumerate}
\end{lemma}

\begin{lemma}[Large cubic blocks do not intersect]\label{lem:largecubic}
A maximal complete cubic block of size at least four meets no other
maximal cubic block.
\end{lemma}
\begin{proof}
Otherwise select $a,b,c,d$ in the large block and $a,e,f$ in the other,
with sole common point $a$. Rule A on $abc,aef$, on $abd,aef$, and on
$acd,aef$ forces respectively $bcef,bdef,cdef$. It excludes
\[
 abce,abcf,abde,abdf,acde,acdf,\quad abef,acef,adef.
\]
Rule B on $abcd+e$ and $abcd+f$ excludes every remaining quartet with
three points in $abcd$ and one of $e,f$: a nonzero outside star in that
rule would include an already excluded quartet.

At context $\{d,e,f\}$ with directions $a,b,c$, the $ab$ and $ac$
Hessians are one, from $abd$ and $acd$. The $bc$ Hessian is
\[
 c_{bcd}+t_{bcde}+t_{bcdf}+t_{bcef}=1+0+0+1=0.
\]
This contradicts RES.
\end{proof}

Remove these disjoint large blocks from the cubic support by setting
their vertices to zero. The remaining cubic hypergraph is linear:
distinct triples meet in at most one point.

\begin{lemma}[Pasch completion]\label{lem:paschcomplete}
In the linear cubic remainder, the terms $abc,crs,brt$ on six distinct
labels force the term $ast$.
\end{lemma}
\begin{proof}
The explicit contradiction obtained from Rules A and C is proved in
Appendix~\ref{app:paschcompletion}. It uses the RES triangle on $a,r,s$
at context $\{b,c,t\}$, not an assumption about integer lifts.
\end{proof}

\begin{lemma}[Pairwise intersection]\label{lem:pairwise}
Every connected component of the linear cubic remainder is pairwise
intersecting.
\end{lemma}
\begin{proof}
A shortest path in the intersection graph between disjoint terms would
contain three consecutive terms whose first and last are disjoint.
They have the form
\begin{equation}\label{eq:loose}
 crs,\qquad abc,\qquad buv
\end{equation}
on seven distinct labels. We exclude this pattern.

No cross triple $axy$, for $x\in\{r,s\}$, $y\in\{u,v\}$, can occur.
For example, $aru$ together with $abc,crs$ would force $bsu$ by
Lemma~\ref{lem:paschcomplete}; that shares the pair $bu$ with $buv$.
The other cases are relabelings. A triple $bxy$ or $cxy$ likewise
shares a pair with one of the known terms. Thus $abc$ is the sole cubic
on $abcxy$. Rule C makes
$(t_{abxy},t_{acxy},t_{bcxy})$ either $000$ or $111$.

Let $k$ count cross pairs giving $111$. Rule A on $abc,crs$ forces
$abrs$, while on $abc,buv$ it forces $acuv$, with the corresponding
other quartets excluded. At context $\{r,s,u,v\}$ and directions
$a,b,c$, the positive-ANF counts are
\begin{equation}\label{eq:kodd}
 (1+k,1+k,k).
\end{equation}
Their Boolean reductions satisfy RES only if $k$ is odd, so some cross
pair, say $ru$, gives $111$.

The five-set $abrsu$ is cubic-free by linearity and the excluded cross
triples. It contains $abrs$ and $abru$, so Lemma~\ref{lem:purefive}
completes it and gives $absu$. Rule C on $abcsu$ then makes $su$ a
$111$ cross pair. Similarly the cubic-free set $acruv$ contains
$acru,acuv$; completion gives $acrv$, so $rv$ gives $111$. Finally
$abrsv$ contains $abrs,abrv$ and completes to give $absv$, so $sv$
also gives $111$. Now $k=4$, contradicting its oddness. Pattern
\eqref{eq:loose} is impossible.
\end{proof}

\Needspace{12\baselineskip}
\begin{proposition}[Cubic projection]\label{prop:projection}
Every nonempty connected cubic component is one of:
\begin{enumerate}[label=\textup{(\roman*)}]
\item a complete cubic hypergraph on at least four vertices;
\item a star $a+P_i$ with pairwise disjoint pairs $P_i$;
\item a Pasch system on six vertices, with triples $abc,ade,bdf,cef$;
\item the seven Fano lines on seven vertices.
\end{enumerate}
A single triple is included in the star case here. Later we treat it
as a complete block of size three.
\end{proposition}
\begin{proof}
Lemma~\ref{lem:largecubic} handles the large complete blocks. In each
remaining connected component, Lemma~\ref{lem:pairwise} gives pairwise
intersection and the hypergraph is linear. If all terms share one point,
their other pairs are disjoint and form a star.

Otherwise take $abc,ade$ and a term not through $a$. To meet both it
has, after relabeling, the form $bdf$. Pasch completion supplies $cef$.
Each of these six points lies on two of the four triples. A further
term meeting all four triples once must therefore contain exactly two
old points and one new point $g$: if it contains $m$ old points, its
total incidence count is $2m=4$. Its old pair must be one of
$af,be,cd$. Suppose $afg$ occurs. Applying Pasch completion to
$abc,bdf,afg$ gives $cdg$, and to $abc,ade,cdg$ gives $beg$. These
are exactly the Fano lines.

There can be no further term. Each Fano point lies on three lines;
a new term with $m$ old points would meet the seven lines a total
of $3m$ times, whereas pairwise intersection and linearity require
seven. No integer $m$ satisfies $3m=7$.
\end{proof}

This proposition classifies the cubic projection, not the full ANF.
The next two sections supply the separation that is still missing.

\section{Isolating the linear cubic components}\label{sec:linear}
The stars with at least two petals, Pasch systems and Fano systems can
be separated completely, but this needs a stronger statement than
Proposition~\ref{prop:projection}.

\begin{lemma}[Two-petal core extension]\label{lem:core}
Let $C=\{a,b,c,d,e\}$ have exactly the cubic terms $abc,ade$. Restrict
a zero-quadratic quartic RES to $C\cup X$, where $|X|\leq3$, and assume
that no cubic term uses both $C$ and $X$. Cubic terms wholly in $X$
are allowed. Then the only quartic meeting $C$ is $bcde$.
\end{lemma}
\begin{proof}
Rule A fixes the quartets inside $C$. Appendix~\ref{app:core} excludes
quartics with one, two and three outside points, in that order. The
last step explicitly permits a wholly outside cubic term; that
permission is needed when applying the lemma globally.
\end{proof}

\begin{proposition}[Full isolation and forced quartics]\label{prop:linearisolate}
Let $D$ be a connected linear cubic component with at least two terms.
No quartic meets both $D$ and its complement. Its internal quartics
are uniquely forced as follows:
\begin{enumerate}[label=\textup{(\roman*)}]
\item For a star $a+P_i$, they are all unions $P_i\cup P_j$, $i\ne j$.
\item For the Pasch system $abc,ade,bdf,cef$, they are $bcde,acdf,abef$.
\item For a Fano system, they are the seven complements of its lines.
\end{enumerate}
\end{proposition}
\begin{proof}
By Proposition~\ref{prop:projection}, the list of cubic types is
exhaustive. Every five-point restriction of a Pasch system has two
cubic terms: deleting a point removes two of its four terms. Every
five-point restriction of a Fano system also has two: deleting two
points removes $3+3-1=5$ of its seven lines. Rule A on these restrictions
determines every internal quartet, since every four-set lies in a
five-set. It gives the three listed Pasch quartets and the seven
complements of Fano lines. For the latter description, two Fano lines
through a point have as symmetric difference the complement of the
third line through that point.

For a crossing quartet $T$, choose a five-point core inside $D$
containing $T\cap D$, which has at most three points. In Pasch, extend
the chosen points to any five. In Fano, a chosen triple lies in a union
of two lines: take the line through two points and a line through the
third, or adjoin another line when the triple is itself a line. Such
a union is a five-point core. On the zero restriction to this core
and $T$, no cubic mixes the core with $T\setminus D$, by cubic
connectedness. Lemma~\ref{lem:core} excludes the crossing quartet.

For a star, write its disjoint pairs as $P_i$. Rule A forces every
$P_i\cup P_j$. If a crossing quartet uses at most two star points,
choose two petals containing them. Three star points that include
the center, or a complete petal, also fit a two-petal core. The core
lemma applies. The remaining crossing case consists of leaves from
three different petals and an external point. Choose the core from
the first two petals and restrict to it and $T$. The third leaf's
mate is absent, so this restriction has no mixed cubic. The two-outside
part of Lemma~\ref{lem:core} again excludes $T$.

An internal quartic containing the center and three leaves either fits
a two-petal core, where Rule A excludes it, or uses three petals. In
the latter case omit the third leaf's mate and use the one-outside
part of the core lemma. A quartic on four leaves has petal multiplicity
$2+2$, $2+1+1$ or $1+1+1+1$. The first type is forced. For the second,
choose a core from the doubled petal and one singleton's full petal;
the remaining leaf is an unpaired outside point. For the third, use
two full petals as core and the other two unpaired leaves outside.
The corresponding core restrictions exclude both types. This covers
every internal and crossing quartet at arbitrary star size.
\end{proof}

The omitted-mate restrictions are important: a proper two-petal core
is not globally isolated from a larger star. We have checked the
no-mixed-cubic hypothesis where the core lemma is actually used.

\begin{proposition}[Positive lifts of the isolated linear pieces]\label{prop:linearlift}
Each piece in Proposition~\ref{prop:linearisolate} has repeated minima
for its positive integer ANF Hessians, and those Hessians are nonnegative.
\end{proposition}
\begin{proof}
For a star let $y_0=x_a$ and $y_i=x_{P_i}$. Its polynomial is
$E_2(y_0,\ldots,y_k)$. For three directions from distinct groups, put
$\alpha_i=1$ for the center group and otherwise let $\alpha_i$ be the
indicator that the direction's partner is in the context. The three
Hessians are pair products of three zero-one indicators. Their integer
triangle is in $\PP$, so its minimum repeats. Two directions from one
pair have zero cross Hessians to a third direction and a nonnegative
within-pair Hessian. These are all cases. This is a direct argument,
not an unproved nonlinear-substitution closure.

For the Fano piece use lines
\[
 abc,\ ade,\ bdf,\ cef,\ afg,\ beg,\ cdg.
\]
Adjoin $z$ to every line and retain the seven internal complementary
quartets. Identify $z$ with $0\in\F^3$ and set
\[
 a=100,\ b=010,\ c=110,\ d=001,\ e=101,\ f=011,\ g=111.
\]
The resulting fourteen quartets are precisely the affine planes of
$\F^3$. Distinct planes are disjoint or meet in two points. If two
nonparallel planes meet, the symmetric difference is a plane too:
for distinct nonzero linear forms $u,v$, the indicator of the symmetric
difference of $\{u=c\}$ and $\{v=d\}$ is that of
$\{u+v=1+c+d\}$. Hence Lemma~\ref{lem:colored} applies. Setting $z=1$
in this integer potential recovers the Fano polynomial and preserves
the Hessian condition by Lemma~\ref{lem:counts}.

The seven augmented quartets for Pasch are
\[
 zabc,\ zade,\ zbdf,\ zcef,\ bcde,\ acdf,\ abef.
\]
They are exactly the preceding affine-plane quartets avoiding $g$.
Their intersection and symmetric-difference conditions are inherited,
so the same colored-count argument applies. Restricting to $z=1$
gives the required Pasch potential. All coefficients in every piece
are positive, proving nonnegativity.
\end{proof}

Remove these isolated nonlinear pieces by a zero restriction. By
Proposition~\ref{prop:projection}, the remaining cubic terms are on
pairwise disjoint complete cubic blocks $B$, now of size at least
three, including the single-triple case. Coordinates outside these
blocks are \emph{cubic-unused}; they can still participate in quartics.

\section{Complete cubic blocks and quartic attachments}\label{sec:blocks}
We now work after the isolated pieces of Section~\ref{sec:linear} have
been removed. The cubic blocks are disjoint complete sets of size at
least three. Fix one, $B$. All calculations in this section are Boolean
unless stated otherwise. Write $E_r(B)=\sum_{A\in\binom{B}{r}}x_A$.

\subsection{Internal quartics}
\begin{lemma}\label{lem:internal}
The quartic support wholly inside $B$ is as follows:
\begin{itemize}
\item $|B|=3$: none;
\item $|B|=4$: an arbitrary internal bit;
\item $|B|=5$: empty, one quartet, or all five quartets;
\item $|B|\geq6$: empty or every four-subset of $B$.
\end{itemize}
\end{lemma}
\begin{proof}
On a five-set in $B$, every pair-context Hessian has two cubic
contributions, which cancel. The omitted-point argument gives zero,
one or all five quartets and settles the small cases.

For a six-set $Q\subseteq B$, encode each quartet by its complementary
pair, making a graph $K$ on $Q$. The number of quartets on $Q-v$ is
$\deg_K(v)$, so every degree is $0,1$ or $5$. With no degree-five
vertex $K$ is a matching. One such vertex, with no second, gives a
five-leaf star. Two such vertices force each remaining degree to be
at least two, hence five; then $K$ is complete.

A nonempty matching is impossible. Choose an available triple containing
one endpoint of a matching edge but not its mate, and a complete second
matching edge if one exists; for a single edge use two isolated vertices.
Its three cut degrees toward the complementary context have parity
$(1,0,0)$. They are the three quartic Hessians in reverse available-pair
order: a quartet's omitted pair joins the remaining available point
to one context point. In a five-leaf star, choose the center and two
leaves as directions; the cut-degree parities are again $(1,0,0)$.
In either case the context has three $B$ points, adding the cubic
triangle $(1,1,1)$ and producing a forbidden two-one vector.

Thus on every six-set there are no quartets or all quartets. For
$|B|\geq6$, adjacent four-subsets differing in one point fit together
in a six-set and have equal coefficients. Connectivity under one-point
replacement makes all coefficients equal on $B$.
\end{proof}

\subsection{Three, two and one block point}
\begin{lemma}[Three-point attachment]\label{lem:sigma}
A quartic with three points in $B$ can occur only when $|B|=3$ or $4$.
There is at most one outside point $x$ used in this way, and its
contribution is $xE_3(B)$. At size four it forces the internal $E_4(B)$.
\end{lemma}
\begin{proof}
For $|B|\geq4$, Rule B propagates a present $abcx$ across all triples
of $B$ and forces every internal quartet. Triple adjacency gives the
propagation. If $|B|\geq5$, take directions two $B$ points and $x$,
with three other $B$ points in the context. The first Hessian has
three cubic and three internal-quartic contributions, hence is zero;
each cross Hessian has three contributions from $xE_3(B)$, hence is
one. This is forbidden. At size three the assertion is direct. Two
outside points attached to the same cubic triple would contradict
Rule C on that triple and the two points.
\end{proof}

Write $\sigma_x=1$ for this unique point, when present, and zero
otherwise. Coordinates with $\sigma=1$ will be called point attachments.

\begin{lemma}[Pair coefficients]\label{lem:epsilon}
For any outside pair $x,y$ there is a bit $\eps_{xy}$ such that
\begin{equation}\label{eq:epsilon}
 t_{pqxy}=\eps_{xy}\qquad(p,q\in B,\ p\ne q).
\end{equation}
An edge $\eps_{xy}=1$ cannot be incident with a point attachment.
\end{lemma}
\begin{proof}
Restrict to a cubic triple in $B$ and $x,y$. Rule C makes its three
two-$B$ quartets all zero or all one, and makes them zero if either
containing-cubic quartet occurs. Adjacency of triples propagates the
common bit across every pair of $B$; for $|B|=3$ this is direct. The
last exclusion is the same Rule C applied at a point attachment.
\end{proof}

\begin{lemma}[No one-point intersection]\label{lem:oneB}
There is no quartic with exactly one point in $B$.
\end{lemma}
\begin{proof}
Fix outside $x,y,z$ and put $u_p=t_{pxyz}$ for $p\in B$. At context
$\{y,z\}$ with directions $p,q,x$, the Hessians are
\begin{equation}\label{eq:oneB}
 (\eps_{yz},u_p,u_q).
\end{equation}
If the three outside $\eps$ bits include both zero and one, a row
with first entry one makes every $u_p$ equal; a row with first entry
zero prevents two of them from being one. Thus they all vanish.

If all three $\eps$ bits are one, the $u_p$ again have one common
value $u$, and the endpoints have no point attachment by
Lemma~\ref{lem:epsilon}. Choose distinct $p,q,r\in B$. At directions
$p,q,x$ and context $\{r,y,z\}$ the Hessians are
\[
 (1+\eps_{yz},\eps_{xy}+\eps_{xz}+u,
                  \eps_{xy}+\eps_{xz}+u)=(0,u,u).
\]
Hence $u=0$.

If all $\eps$ bits are zero, at most one $u_p$ is one by~\eqref{eq:oneB}.
Suppose $u_p=1$ and choose two other $q,r\in B$. Choose $x$ as the
point attachment if that point lies in $\{x,y,z\}$, and otherwise
choose any of the three; consequently $\sigma_y=\sigma_z=0$.
At context $\{r,y,z\}$ the directions $p,q,x$ now give $(1,1,0)$,
again forbidden. Cubic $xyz$, if present, contributes to none of
these pairs, each containing a $B$ direction.
\end{proof}

\subsection{The outside attachment graph}
Regard the bits $\eps_{xy}$ as a graph on $E\setminus B$. For an
outside set $S$, let $e(S)$ count its induced $\eps$ edges and
$\sigma(S)=\sum_{x\in S}\sigma_x$. Choose distinct $p,q,r\in B$ and
an outside direction $x\notin S$. At context $\{r\}\cup S$,
Lemma~\ref{lem:oneB} gives the exact Boolean triangle
\begin{equation}\label{eq:attachrow}
 (1+\sigma(S)+e(S),\deg_S(x),\deg_S(x)).
\end{equation}
Thus RES implies
\begin{equation}\label{eq:odddegree}
 \deg_S(x)\text{ odd}\quad\Longrightarrow\quad
          \sigma(S)+e(S)\text{ even}.
\end{equation}

\begin{lemma}[Attachment graph]\label{lem:attachgraph}
The graph $\eps$ is empty, a single edge or a single triangle. A
nonempty graph excludes every point attachment. If the graph is a
triangle, it is the vertex set of another cubic block, and both
that block and $B$ have size three.
\end{lemma}
\begin{proof}
An induced path with edges $xy,xz$ but not $yz$ contradicts
\eqref{eq:odddegree}: use direction $y$ and $S=\{x,z\}$. The degree
and induced-edge count are one, and the endpoints have no point
attachment. Hence the graph is a union of cliques. A clique of size
four is impossible: use one vertex as direction and three neighbors
as $S$, giving odd degree and three induced edges. Two nontrivial
components are impossible: for edges $xy,uv$ in different components
use direction $x$ and $S=\{y,u,v\}$. A point attachment $w$ beside an
edge $xy$ is impossible by direction $x$, $S=\{y,w\}$. These selections
prove the stated graph list and exclude all point attachments when
it is nonempty.

For a triangle $xyz$, take directions $p\in B,x,y$ at context
$\{r,z\}$, where $r\in B-p$. The Hessians are $(1,1,c_{xyz})$;
the possible quartic with one $B$ point is absent by
Lemma~\ref{lem:oneB}. Thus $xyz$ is cubic and belongs to another
complete cubic block $C$. Applying pair constancy from the viewpoint
of $C$, with an outside $B$ pair, forces every pair in $C$ to be an
edge in the graph for $B$. Hence $|C|=3$.

If $|B|\geq4$, take one available $B$ point and three $B$ context
points, two available $C$ points and the remaining $C$ point in the
context. The two cross Hessians have three contributions each, and
the within-$C$ Hessian has one cubic plus three quartic contributions.
The resulting Boolean vector is $(0,1,1)$, impossible. Therefore
$|B|=3$ as well.
\end{proof}

\begin{lemma}[Internal bit beside an edge]\label{lem:delta}
If $\eps$ is the edge $uv$, there is no internal quartic for
$|B|\geq5$. For $|B|=4$ either internal bit is allowed by the
necessary restrictions; for $|B|=3$ there is none.
\end{lemma}
\begin{proof}
For $|B|\geq5$, choose two available $B$ points and $u$, with three
other $B$ points and $v$ in the context. Both cross Hessians are
three modulo two, hence one. The within-$B$ Hessian is one plus the
internal-quartic Hessian. RES therefore forces the internal-quartic
contribution to be zero.
On $|B|=5$, a single internal quartet gives value one for a pair
inside it at the remaining three-point context; all quartets give
three. For $|B|\geq6$ the common internal bit times $E_4(B)$ also
gives three when nonzero. Lemma~\ref{lem:internal} therefore excludes
every nonempty internal possibility in these sizes. Size four has
no such three-point context after two $B$ directions are chosen.
\end{proof}

\subsection{Isolation in the full ANF}
\begin{lemma}[Cubic usage of attachment coordinates]\label{lem:unused}
A point attachment and the endpoints of a single-edge attachment are
cubic-unused.
\end{lemma}
\begin{proof}
If a point attachment $x$ lay in another cubic block $C$, its quartet
with three $B$ points would have exactly one $C$ point, contrary to
Lemma~\ref{lem:oneB} applied to $C$. If an edge endpoint $u$ lay in
$C$ but $v$ did not, its two-$B$ quartet would similarly have one
$C$ point. If both endpoints lay in $C$, pair constancy for $C$
would force a complete outside clique of size at least three in
the graph for $B$, contrary to the single-edge case. The earlier
linear components cause no exception because their crossing
quartics have already been excluded.
\end{proof}

\begin{lemma}[No further quartic interaction]\label{lem:fullisolation}
The attached point or pair has no quartic interaction outside its
piece with $B$. The joined two-three-point-block piece is also closed
in the full nonlinear ANF.
\end{lemma}
\begin{proof}
Suppose $\sigma_x=1$. For $p\in B$ and an outside $y\ne x$, use
directions $p,x,y$ with two other $B$ points and arbitrary outside
context $V$ avoiding $x,y$. The first two Hessians are $1,0$.
The remaining entry is the outside quartic Hessian $Q_{xy}(V)$:
$x$ has no cubic usage, the $\eps$ graph is empty, and one-$B$
quartics are absent. RES forces $Q_{xy}(V)=0$ for every $V$.
Uniqueness of Boolean ANF kills every outside quartet containing
$x,y$; varying $y$ excludes them all through $x$.

For an edge $uv$, take directions $p\in B,u,y$ with $y$ outside $B$
and distinct from $u,v$. Use one other $B$ point in the context,
and any outside context $V$ containing $v$. The first two entries
are again $1,0$, so the outside Hessian $Q_{uy}(V)$ vanishes for all
such $V$. It is a homogeneous quadratic polynomial, since $u$ has
no cubic terms and the original quadratic part is zero. It has the
form $vA+Q'$ with $A$ linear and $Q'$ homogeneous quadratic on the
other outside variables. At $v=1$ its linear and quadratic monomials
are distinct. ANF uniqueness kills both coefficient groups. Thus
$Q_{uy}$ is identically zero, not merely zero on one face. Every
outside quartet through $u$ contains a possible $y\ne v$, so none
exists. The argument is symmetric for $v$.

In the two-three-point-block case, apply the coefficient classification
from both blocks. One-block-point quartics vanish; the only two-block
pair graph is the already occupied triangle; and point attachments
are excluded by that nonempty graph. Hence no quartet crosses the
union of the two blocks.
\end{proof}

The homogeneous-degree argument in the edge case is essential: an
arbitrary polynomial can vanish on $v=1$ without being identically
zero. Here its separated degree-one and degree-two coefficients
make the inference valid.

\begin{proposition}[Full nonlinear decomposition]\label{prop:decomposition}
The nonlinear part of~\eqref{eq:anf} separates on disjoint vertex sets
into the isolated linear pieces of Section~\ref{sec:linear}, the
following complete-block pieces, and a pure-quartic remainder:
\begin{enumerate}[label=\textup{(\roman*)}]
\item $E_3(B)+Q_B$, where $Q_B$ is an internal choice from
Lemma~\ref{lem:internal};
\item $E_3(B)+xE_3(B)$ for $|B|=3$;
\item $E_3(B)+E_4(B+x)$ for $|B|=4$;
\item $E_3(B)+uvE_2(B)+\delta E_4(B)$, where $\delta=0$ except
that either bit is possible at $|B|=4$;
\item $E_3(B)+E_3(C)+E_2(B)E_2(C)$ for disjoint three-point $B,C$.
\end{enumerate}
This is a necessary decomposition for the lifting proof, not a claim
of uniqueness or a classification under arbitrary coordinate changes.
\end{proposition}
\begin{proof}
For each remaining complete cubic block, quartets meeting it in
four, three, two or one points are respectively covered by
Lemmas~\ref{lem:internal}, \ref{lem:sigma}, \ref{lem:epsilon}--\ref{lem:delta},
and \ref{lem:oneB}. Lemmas~\ref{lem:unused} and
\ref{lem:fullisolation} give full separation of the resulting pieces.
Count a joined pair of three-point blocks once. Every remaining term
is quartic on coordinates in no cubic piece. Their zero restriction
is still RES and pure-quartic. This exhausts every nonlinear monomial.
\end{proof}

\section{Integer counts and completion of the lift}\label{sec:completion}
All polynomials in this section are over $\Z$. By
Proposition~\ref{prop:decomposition}, they are the literal positive
interpretations of the original Boolean monomials, on genuinely
disjoint vertex sets. The count formula~\eqref{eq:count} supplies
nonnegativity throughout. It remains to check repeated minima.

\begin{lemma}[Complete-block piece counts]\label{lem:piececounts}
Each complete-block piece in Proposition~\ref{prop:decomposition} has
repeated minima in every integer Hessian triangle.
\end{lemma}
\begin{proof}
For an isolated $B$ the cubic part adds the same integer
$k=|U\cap B|$ to every entry of a within-$B$ triangle. Its internal
quartic support is empty, one quartet or all quartets on $B$, according
to Lemma~\ref{lem:internal}. A single quartet satisfies
Lemma~\ref{lem:colored}, and the complete quartic potential has common
Hessians $\bin{k}{2}$. Thus those quartic minima repeat, as do their
common shifts. Triangles meeting the exterior of the isolated piece
have zero cross entries and a nonnegative within-piece entry.

For $|B|=3$ with point attachment $x$, a triangle using $x$ and two
$B$ directions has both cross entries zero. A triangle wholly in $B$
has equal entries. For $|B|=4$ with a point attachment, the polynomial
is $E_3(B)+E_4(B+x)$. The quartic part contributes the same value to
each pair in any available triangle. If $x$ is a direction, only
the within-$B$ entry receives an additional nonnegative cubic count;
otherwise the cubic counts are also equal.

For a pair attachment $uv$, a triangle wholly in $B$ has equal counts.
For directions two $B$ points and $u$, put $k=|U\cap B|$ and
$t=[v\in U]$. The entries, in within-$B$, first-cross, second-cross
order, are
\begin{equation}\label{eq:paircounts}
 \left(k+\delta\bin{k}{2},\ kt,\ kt\right).
\end{equation}
The first is at least the other two because $k\geq0$, $t\in\{0,1\}$
and $\delta\geq0$. With one $B$ direction and both $u,v$ available,
the cross entries are zero and the $uv$ entry is $\bin{k}{2}$.
These exhaust the available triangle types in that piece.

For joined three-point blocks $B,C$, a triangle in one block has
equal counts. With two $B$ directions and one $C$ direction put
$k=|U\cap B|\leq1$ and $l=|U\cap C|\leq2$. The entries are
\begin{equation}\label{eq:twoblocks}
 \left(k+\bin{l}{2},\ kl,\ kl\right).
\end{equation}
For $k=0$ the inequality is immediate; for $k=1$, $l=0,1,2$ gives
$1\geq0$, $1=1$, $2=2$. The reverse orientation is symmetric. Thus
every displayed triangle has a repeated minimum.
\end{proof}

Table~\ref{tab:pieces} summarizes the separation and count mechanism.
The small internal cases and the allowed $\delta$ at size four are
part of the statement, not exceptions silently omitted from a general
formula.

\begin{table}[htbp]
\centering\small
\begin{tabular}{@{}p{.23\textwidth}p{.39\textwidth}p{.30\textwidth}@{}}
\toprule
Piece & Positive nonlinear potential & Repeated-minimum mechanism\\
\midrule
Star & $E_2(x_a,x_{P_1},\ldots,x_{P_k})$ & Partner-indicator products;
zero cross counts within a pair.\\[4pt]
Pasch or Fano & Cubic lines plus forced quartics & Augmented affine-plane
quartets and Lemma~\ref{lem:colored}.\\[4pt]
Isolated cubic block & $E_3(B)+Q_B$ & Common cubic shift of quartic counts.\\[4pt]
Point on $B$, $|B|=3$ & $E_3(B)+xE_3(B)$ & Two cross counts zero.\\[4pt]
Point on $B$, $|B|=4$ & $E_3(B)+E_4(B+x)$ & Common quartic shift;
nonnegative extra within-$B$ count.\\[4pt]
Pair $uv$ on a block & $E_3(B)+uvE_2(B)+\delta E_4(B)$ &
Equation~\eqref{eq:paircounts}, or two zeros.\\[4pt]
Two blocks of size $3$ & $E_3(B)+E_3(C)+E_2(B)E_2(C)$ &
Equation~\eqref{eq:twoblocks}.\\[4pt]
Pure-quartic remainder & $\sum_{T\in\DD'}x_T$ & Isolated complete
quartic blocks and colored-context counts.\\
\bottomrule
\end{tabular}
\caption{The full nonlinear pieces used by the proof. Here $Q_B$ is
as in Lemma~\ref{lem:internal}; in a pair attachment $\delta=0$ except
that either bit is possible when $|B|=4$.}\label{tab:pieces}
\end{table}

\begin{proof}[Proof of Theorem~\ref{thm:main}]
Remove the affine part of $F$. Proposition~\ref{prop:linearisolate}
and Proposition~\ref{prop:decomposition} separate every nonlinear
term into the pieces of Table~\ref{tab:pieces}. The linear cubic pieces
have repeated integer Hessian minima by Proposition~\ref{prop:linearlift}.
Lemma~\ref{lem:piececounts} handles the complete-block pieces. The
pure-quartic remainder is treated by the isolated-block and colored
count arguments of Section~\ref{sec:pure}.

All these Hessians are nonnegative and cross-piece Hessians vanish.
Lemma~\ref{lem:glue} therefore proves repeated minima for the entire
positive nonlinear ANF. Restoring $\ell$ changes no Hessian. Parity
agrees coefficient by coefficient with~\eqref{eq:anf}. Finally
Proposition~\ref{prop:bridge} supplies every relation~\eqref{eq:full}.
If there are no cubic terms, the pure-quartic argument applies directly;
if there are no nonlinear terms, the affine function suffices. All
small ground sets are included by these same cases.
\end{proof}

The proof establishes compatibility of actual integer counts, not just
their residues. An arbitrary integer repeated-minimum triangle need
not reduce to $\PP$, so the reverse implication was never assumed.

\section{Scope, further extensions, and assurance}\label{sec:assurance}
\subsection{Scope and further directions}
The conclusion applies to arbitrary finite ground sets, degree at most
four and zero quadratic ANF part in the specified coordinates. It
produces the canonical positive nonlinear ANF, with any integer affine
part of the prescribed parity. Nonzero quadratic parts and the general
quartic lifting problem are outside this theorem. The decomposition
is used as a necessary structural reduction; no uniqueness,
coordinate-change classification or labelled enumeration is asserted.
The optional code interpretation in Appendix~\ref{app:codes} is not a
premise of the lifting argument.

\subsection{Research standard, status and verification}
The results have \emph{candidate} status under AIM-R v2.6
Accepted~\cite{AIMR}. The supporting arguments are analytic. No SAT
certificate, census or finite-to-universal computational inference
is a premise, and no formalization is supplied. The proof notes and an earlier manuscript received AI mathematical
examination, and the manuscript received a fresh-context AI exposition
audit. The accompanying report records their scopes and the local
corrections carried into this edition. Compilation and artifact checks do
not provide mathematical verification.

\Needspace{8\baselineskip}
\subsection{AI assistance and actual human assessment}
GPT systems assisted with mathematical development, exposition and
internal proof examination. Claude (Anthropic) reviewed the shared
lifting framework in the preceding RES paper; ChatGPT (OpenAI) provided
adversarial AI and exposition review of an earlier draft of this paper. Robert Barritz
selected the research target and retains responsibility for release
and corrections. No human mathematician has examined this work.

\subsection{Tools and computational resources}
The theorem and its appendices can be checked without running software.
LaTeX and PDF tools were used for document preparation. Historical finite
checks are ancillary evidence described in the support report; they are
not needed by the proof.

\subsection{Reproducibility and supporting material}
The accompanying file
\texttt{res\_quadratic\_free\_quartic\_support\_v1.zip}
contains the article source, the identical reading PDF,
\texttt{VERIFICATION\_REPORT.md}, an exact claim/dependency map,
and the retained analytic proof and audit sources. Its manifest fixes
their identities. The report distinguishes direct proof inspection
from file-integrity checks and historical computation. The support archive accompanies this preprint. Its
\texttt{REBUILD.md} describes file-integrity checks and scratch document
compilation.

\subsection{Reuse and corrections}
Original text and supporting mathematical material are offered under
CC0 1.0, subject to separately identified third-party rights. Sources
are attributed in the bibliography. The approved public correction
route is \url{https://tally.so/r/XxVr7O}. Material corrections should identify the
affected draft and claim, and will be recorded in a versioned successor.

\appendix
\section{Five-point coefficient rules and Pasch completion}\label{app:rules}
All calculations in this appendix are in $\F$, and a displayed triangle
must belong to $\PP$. One elementary observation is useful: if two vectors
of $\PP$ differ in exactly one coordinate, their other two coordinates
are zero. This follows by inspecting $000,100,010,001,111$.

\subsection{Rule A}
On $abcde$, suppose the cubic support is exactly $abc,ade$. This is
the support induced by two distinct maximal blocks meeting in $a$:
any additional triple would put a pair of one block in another,
contradicting Lemma~\ref{lem:cubicblocks}. Put
\[
 A=t_{bcde},\quad B=t_{acde},\quad C=t_{abde},\quad
 D=t_{abce},\quad E=t_{abcd}.
\]
Pair-context triangles include
\begin{equation}\label{eq:rulea1}
 (E,D,1+B),\quad(E,D,1+C),\quad
 (1+D,1+B,A),\quad(1+E,1+C,A).
\end{equation}
For example, the first two use contexts $ac$ and $ab$, with the
remaining three directions. If $B\ne C$, the first two force $D=E=0$.
The last two then have forms $(1,1,A)$ and $(1,0,A)$, in some order,
forcing both $A=1$ and $A=0$. Hence $B=C=x$. Exchanging the two petals
also gives $D=E=y$.

Other pair-context rows, including the last row of~\eqref{eq:rulea1},
give
\[
 (x,x,A),\quad(y,y,A),\quad(y,y,1+x),\quad
 (x,x,1+y),\quad(1+y,1+x,A).
\]
If $x=1$, the first vector forces $A=1$, the fourth forces $y=0$,
and the last becomes $(1,0,1)$, forbidden. By symmetry $y=1$ is also
impossible. Thus $x=y=0$ and the last vector forces $A=1$. The sole
quartic is $bcde$.

\subsection{Rule B}
Let $B=\{a,b,c,d\}$ have all four cubic terms, with no cubic using
the fifth point $e$. Put $u=t_B$ and
$v_p=t_{e+(B-p)}$ for $p\in B$. At context $\{r,e\}$, the directions
$B-r$ have Hessians equal to the complements of the corresponding
three $v$ values. Therefore no triple of $v$ values contains exactly
one one. With four values, their total number of ones is $0,3$ or $4$.

At a two-point context inside $B$, the remaining directions $i,j,e$
give $(u,v_j,v_i)$: two cubic contributions to the $ij$ Hessian cancel.
If $u=0$, no pair of $v$ values can both be one, so all vanish. If
$u=1$, every pair agrees, so the values are all zero or all one.
The possibilities are exactly empty support, $\{B\}$, and all five
quartets. These assignments also satisfy the pair-context rows;
empty and singleton contexts already have the stipulated cubic pattern.

\subsection{Rule C}
Suppose $abc$ is the sole cubic on $abc+r+s$. Write
\[
 A=t_{bcrs},\quad B=t_{acrs},\quad C=t_{abrs},\quad
 D=t_{abcs},\quad E=t_{abcr}.
\]
The ten pair-context triangles, up to permutation within a triangle,
are
\begin{align*}
 &(C,B,A),\\
 &(1+D,B,A),\quad(1+D,C,A),\quad(1+D,C,B),\\
 &(1+E,B,A),\quad(1+E,C,A),\quad(1+E,C,B),\\
 &(E,D,A),\quad(E,D,B),\quad(E,D,C).
\end{align*}
If $D\ne E$, comparison of the second and third lines forces
$A=B=C=0$. This leaves one of $D,E$ equal to one. If $D=E=1$, the
last line forces $A=B=C=1$, while the second line then contains
$(0,1,1)$, impossible. In the remaining case $D=E=0$, the second
line forces $A=B=C$. Hence the support is empty, one of $abcr,abcs$,
or the triple $abrs,acrs,bcrs$, as claimed.

\subsection{The six-point completion argument}\label{app:paschcompletion}
Work in a linear cubic hypergraph containing $abc,crs,brt$ on six
distinct labels. Suppose $ast$ is absent. Rule A on the three pairs
of known triples forces respectively
\[
 abrs,\quad acrt,\quad bcst.
\]
It excludes every other quartet on each of the corresponding five-sets;
in particular
\[
 abcr,abcs,abrt,bcrs,bcrt,brst,crst
\]
are absent. The five-set $abcst$ has sole cubic $abc$: every competing
triple shares a pair with a known one, except the assumed absent $ast$.
Since $bcst$ is present, Rule C forces $abst,acst$.

Similarly $abrst$ has sole cubic $brt$. Its two quartets $abrs,abst$
force the three-term case of Rule C, giving $arst$ and excluding
$abrt,brst$. The analogous restriction on $acrst$ gives the
corresponding exclusions consistently.

Now use directions $a,r,s$ at context $\{b,c,t\}$. The $ar$ Hessian
is one from $acrt$. The $as$ Hessian is zero: its two surviving quartic
contributions are $abst$ and $acst$. The $rs$ Hessian is one from
$crs$, since $bcrs,brst,crst$ are absent. This is $(1,0,1)$, forbidden.
Therefore $ast$ must occur.

\section{Proof of the two-petal core extension}\label{app:core}
Use the notation of Lemma~\ref{lem:core}. Rule A fixes $bcde=1$ and
the other quartets internal to $C$ as zero. We successively exclude
quartics meeting $C$ in three, two and one points. Every restriction
used below is a zero restriction and inherits RES.

\subsection{Three core points and one outside point}
Fix $x\notin C$. The cubic-free five-set $bcdex$ contains $bcde$.
If any quartet on $x$ and three of these four leaves occurred,
Lemma~\ref{lem:purefive} would complete every quartet on $bcdex$.
Rule C on $abc+d+x$ and $abc+e+x$ would then force
$abdx,acdx,abex,acex$ and exclude $abcx$. Rule C on $ade+b+x$ would
also exclude $adex$. At context $\{a,b,c\}$ with directions $d,e,x$
we would have
\[
 H_{de}=c_{ade}+t_{bcde}=0,
 \qquad H_{dx}=t_{abdx}+t_{acdx}+t_{bcdx}=1,
 \qquad H_{ex}=t_{abex}+t_{acex}+t_{bcex}=1.
\]
Thus no quartic on $x$ and three leaves occurs.

A quartet such as $abdx$, with the center and leaves from both petals,
would force the already excluded $bcdx$ by Rule C on $abc+d+x$.
The other three cases are relabelings. Only $abcx,adex$ remain.
If $abcx$ occurred, directions $a,e,x$ at context $\{b,c,d\}$ would
give $(1,1,0)$: the first entry comes from $ade$, the second from
$abcx$, and all competing quartics have been excluded. Interchanging
the petals excludes $adex$. No three-core/one-outside term survives.

\subsection{Two core points and two outside points}
Fix distinct outside $x,y$ and put $v_{pq}=t_{pqxy}$ for $p,q\in C$.
At context $\{q,y\}$ with directions $p,r,x$, the triangle is
\begin{equation}\label{eq:corev}
 (c_{prq},v_{pq},v_{rq}).
\end{equation}
Mixed cubic terms are absent by hypothesis, and the three-core
quartets have just been eliminated.

On each cubic petal, the three $v$ edges have a common value, say
$\alpha$ on $abc$ and $\beta$ on $ade$. A noncubic triple cannot have
two incident $v$ edges. If $\alpha=1$, this excludes $\beta=1$ and
every other edge, leaving exactly the clique $abc$; similarly for
$\beta=1$. If both vanish, all center edges vanish and the remaining
edges form a matching between $\{b,c\}$ and $\{d,e\}$. These cases,
including the empty graph, exhaust the ten possible edges on $C$.

Choose $p\in\{b,c\}$ and $q\in\{d,e\}$, and let $r,s$ be their
respective petal mates. At context $\{p,q,x,y\}$ with directions
$a,r,s$, the Hessians are
\begin{equation}\label{eq:corekill}
 (1+\alpha,1+\beta,1+v_{rs}).
\end{equation}
The first two ones come from the two cubic petals, the last from
$bcde$, and the additional contributions are the displayed $v$ values.
If either petal clique is nonempty, this is a two-one vector. If
both are empty and a matching edge $v_{rs}$ is present, it is again
a two-one vector. Hence every $v$ edge vanishes.

\subsection{One core point and three outside points}
Fix outside $x,y,z$ and put $u_p=t_{pxyz}$. Directions $p,q,x$ at
context $\{y,z\}$ give $(0,u_p,u_q)$, so at most one $u_p$ is one.
Suppose $u_p=1$. Choose $q$ so that the pair $pq$ contains $a$ and
lies in a petal: take $q=a$ for a leaf $p$, and any leaf for $p=a$.
At directions $p,q,x$ and context
\[
 (C\setminus\{p,q\})\cup\{y,z\},
\]
the $pq$ Hessian is one from its unique cubic mate. The core quartet
excludes $a$, and all other relevant quartics with at least two core
points have already vanished. The cross entries are $u_p=1$ and
$u_q=0$. Again the triangle is $(1,1,0)$, impossible.

A cubic $xyz$, if present, contributes to none of these Hessians,
since each direction pair contains a core point. This proves the
lemma with its stated allowance for wholly outside cubic terms.

\section{The optional tetrad-code interpretation}\label{app:codes}
This appendix gives an interpretation of the residual quartets from
Lemma~\ref{lem:residual}. It is not used to prove
Theorem~\ref{thm:main}. The irreducible code classification quoted at
the end is classical.

Let $\mathcal T$ be the residual family, and let $C\subseteq\F^E$
be the binary linear span of its incidence vectors. Distinct
generators intersect evenly, so their binary inner products vanish;
each also has weight four and has zero inner product with itself.
Thus every two words of $C$ are orthogonal. Since
\[
 \wt(u+v)=\wt(u)+\wt(v)-2|\supp(u)\cap\supp(v)|,
\]
induction on a sum of generators shows that every word has weight
divisible by four: $C$ is doubly even.

\begin{proposition}\label{prop:tetrads}
The weight-four words of $C$ are exactly the incidence vectors of
$\mathcal T$.
\end{proposition}
\begin{proof}
One inclusion is immediate. Express a weight-four word as a sum of
a minimal number of distinct generators. If two summands intersect
in two points, their sum is a generator by
Lemma~\ref{lem:residual}. Replacing those two by their sum, with any
further cancellation, shortens the expression. Hence no such pair
occurs in a minimal expression. All its generators are then disjoint,
because their only other possible intersection is zero. The sum has
weight four only if there is a single summand.
\end{proof}

Therefore $C$ is generated by its tetrads and $\mathcal T$ is its
tetrad system. The classical irreducible tetrad codes are
$d_{2k}$, $k\geq2$, $e_7$ and $e_8$, as recorded in
\cite[Section 1.1]{EK}. Here $d_{2k}$ consists of doubly even words
constant on each of $k$ prescribed pairs; $e_7$ is the binary
$[7,3,4]$ dual Hamming code and $e_8$ the $[8,4,4]$ extended Hamming
code. This all-length background statement is separate from that
source's later theorem about length $24$.

The pair-product, seven-point and affine-eight-point examples thus
have familiar coding interpretations. The isolated complete quartic
blocks removed before forming $\mathcal T$ are a separate part of the
RES decomposition. We claim neither a new tetrad-code classification
nor a first connection between coding theory and substitutes
valuations; the latter already appears in~\cite{Hajek}.


\clearpage
\begin{thebibliography}{9}
\small\setlength{\itemsep}{2pt}\setlength{\parskip}{0pt}
\bibitem{Barritz} R. Barritz, \emph{Parity lifting of Boolean Hessian
systems: A smallest obstruction and a cubic lifting theorem},
preprint v1.1, 2026. \url{https://doi.org/10.5281/zenodo.23654291}.
\bibitem{Lehmann} D. Lehmann, \emph{Ultra valuations},
arXiv:1712.04236v4, 2018. \url{https://arxiv.org/abs/1712.04236v4}.
\bibitem{BPL} E. Balkanski and R. Paes Leme, \emph{On the Construction of
Substitutes}, arXiv:1805.03726v2, 2018.
\url{https://arxiv.org/abs/1805.03726v2}.
\bibitem{Hajek} B. Hajek, \emph{Substitute Valuations: Generation and
Structure}, arXiv:0712.3870v3, 2008.
\url{https://arxiv.org/abs/0712.3870v3}.
\bibitem{EK} N. D. Elkies and S. D. Kominers, \emph{On the Classification
of Type II Codes of Length 24}, arXiv:0902.1942v2, 2009.
\url{https://arxiv.org/abs/0902.1942v2}.
\bibitem{Feige} U. Feige, M. Feldman, N. Immorlica, R. Izsak, B. Lucier
and V. Syrgkanis, \emph{A Unifying Hierarchy of Valuations with Complements
and Substitutes}, Proceedings of the Twenty-Ninth AAAI Conference on
Artificial Intelligence, 2015.
\url{https://www.cs.tau.ac.il/~mfeldman/papers/FFIILSc15.pdf}.
\bibitem{AIMR} R. Barritz, \emph{AI Assisted Mathematical Research Public
Release Standard}, AIM-R v2.6 Accepted, 2026.
\url{https://doi.org/10.5281/zenodo.23575097}.
\end{thebibliography}
\end{document}